\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Foundations of Structural Generation}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Foundations of Structural Generation: Length Profiles, Quotient Bounds and Exponential Growth Rates},
  pdfsubject={Generation length in finite-dimensional algebras with multilinear identities},
  pdfkeywords={Length of algebras, multilinear identities, tree Hankel matrices, growth rate}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\gr}{gr}
\newcommand{\V}{\mathcal V}
\newcommand{\R}{\mathcal R}
\newcommand{\cF}{\mathcal F}
\newcommand{\Fq}{\mathbb F_q}
\newcommand{\Nmin}{N_{\min}}
\newcommand{\GR}{g_r}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Foundations of Structural Generation}\\[5pt]
\large Length Profiles, Quotient Bounds and Exponential Growth Rates}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let \(S\) be a generating subspace of a finite-dimensional algebra \(A\).
Its length is the least \(d\) for which the words with at most \(d\)
inputs from \(S\) span \(A\). For a fixed finite signature of multilinear
operations of arities between two and \(r\), impose any family of
multilinear identities of degree at least two. Let \(\Lambda(N)\)
and \(M(B)\) be the maximal lengths under the respective constraints
\(\dim A\le N\) and \(\dim A-\dim S\le B\). We prove over every field that
\[
 \lim_{N\to\infty}\Lambda(N)^{1/N}
 =\lim_{B\to\infty}M(B)^{1/B}
 =\inf_{b\ge1}M(b)^{1/b}.
\]
A quotient bound gives submultiplicativity of \(M\). The passage to
total dimension rests on a restriction theorem that preserves every
occupied degree using \(O_r(B/\log B)\) generators. At a fixed generating
dimension we characterize all length profiles by joint ranks of tree
Hankel matrices and determine the least model dimension for each exact
length. We also prove a sharp length bound for a multilinear operation
with prescribed symmetries among its inputs.
\end{abstract}


\section{Introduction}

Let \(S\) be a generating subspace of a finite-dimensional algebra \(A\).
How long a word is needed to supply the last independent direction
of \(A\)? Length counts input occurrences. For example, the word
\((xx)(xx)\) has length four, even when the intermediate value \(xx\)
can be reused. In a basis \(e_0,\ldots,e_B\) with only the products
\(e_i e_i=e_{i+1}\) for \(0\le i<B\), the last basis vector first appears
at length \(2^B\) starting from \(e_0\). Indeed, the only way
to produce \(e_{i+1}\) doubles the length needed for \(e_i\). For a single associative product,
the span of the words grows at every successive length until it fills
the algebra. The analogous upper bound is then \(B+1\).

We keep the identities fixed and vary both the algebra and its
generating subspace. There are two natural ways to count dimensions.
The total dimension includes the original generators. The \emph{excess}
\(\dim A-\dim S\) counts only independent directions acquired during
generation. The second quantity is convenient for splitting a generation
process into two parts. The space spanned in the first part serves as
the generating space for the second. Its dimension, however, can be
large. Does including these generators in the dimension count change
the exponential growth rate of the maximal length?

\Needspace{8\baselineskip}
\subsection{Main results}
Let \(K\) be any field and let \(\Omega\) be a finite signature of
multilinear operations of arities in \(\{2,\ldots,r\}\), where \(r\ge2\).
Each identity in a possibly infinite set \(\R\) is a linear combination
of words in the same \(d\) variables, each used once per word.
Here \(d\ge2\) may vary with the identity. Write \(\V\) for the class
of \(\Omega\)-algebras over \(K\) satisfying \(\R\). We use no constants.
In particular, even if a particular algebra has a unit, the unit is
never supplied as a word of length zero.

A \emph{generated pair} consists of a nonzero finite-dimensional
\(A\in\V\) and a generating subspace \(S\). Its length \(L(A,S)\)
is the least \(d\) such that all words of length at most \(d\) in \(S\)
together span \(A\). For integers \(1\le k\le N\) and \(B\ge0\), define
\begin{align*}
 \Lambda(N,k)&=\max\{L(A,S):\dim A\le N,\ \dim S=k\},\\
 \Lambda(N)&=\max_{1\le k\le N}\Lambda(N,k),\\
 M(B)&=\max\{L(A,S):\dim A-\dim S\le B\}
     =\max_{k\ge1}\Lambda(k+B,k).
\end{align*}
Each maximum ranges over generated pairs. Lemma~\ref{lem:dimension}
shows that they exist even when \(k\) is unbounded. A subscript
\(\R\) on an extremal function specifies the identities, with the
field and operations fixed. All unmarked logarithms have base two.

\begin{theorem}[Growth rate]\label{thm:rate}
For every such system,
\begin{equation}\label{eq:rate}
 \lim_{N\to\infty}\frac{\log\Lambda(N)}{N}
 =\lim_{B\to\infty}\frac{\log M(B)}{B}
 =\inf_{b\ge1}\frac{\log M(b)}{b}
 =:\sigma(\R).
\end{equation}
There is an explicit positive integer function \(\GR(B)\), depending
only on \(r\), with \(\GR(B)\sim B/\log_r B\), such that
\begin{equation}\label{eq:comparison}
 \Lambda(B+k,k)=M(B)\quad(k\ge\GR(B)),\qquad
 \Lambda(B+1)\le M(B)\le\Lambda(B+\GR(B)).
\end{equation}
Moreover,
\begin{equation}\label{eq:approx}
 \sigma(\R)=\inf_{\substack{\R_0\subseteq\R\\ \R_0\ {\rm finite}}}
                    \sigma(\R_0).
\end{equation}
\end{theorem}

Thus the two ways of counting dimensions give the same exponential
base \(2^{\sigma(\R)}\). The explicit bound \(\GR\) in \eqref{eq:g}
is uniform in the identities. A particular class can require far
fewer generators. For example,
Section~\ref{sec:examples} gives one class where a single generator
attains \(M(B)\) for every \(B\), and another where the least such
generating dimension grows logarithmically.

The finite-dimensional problem has a different formulation. Let \(P_j\)
be the degree-\(j\) piece of the relatively free algebra on \(k\)
generators. A functional \(f\in P_d^*\) tests a degree-\(j\) word
against every way of completing it to degree \(d\). Write \(H_j(f)\)
for the resulting matrix, defined in \eqref{eq:hankel}. The minimum
dimension for length exactly \(d\) is
\begin{equation}\label{eq:intromin}
 \Nmin(k,d)=k+\min_{0\ne f\in P_d^*}
                       \sum_{j=2}^d\rank H_j(f).
\end{equation}
We set the minimum equal to \(+\infty\) when \(P_d=0\).
Theorem~\ref{thm:profiles} uses several functionals simultaneously
to characterize every intermediate dimension as well. The same bound \(\GR(B)\) suffices
to attain the minimum excess for \emph{each} feasible length at budget
\(B\) (Corollary~\ref{cor:stabilize}).

The proof of Theorem~\ref{thm:rate} starts with the length filtration
in Section~\ref{sec:filtration}. Section~\ref{sec:profiles} treats the
finite-dimensional problem. Sections~\ref{sec:cuts}--\ref{sec:rate}
establish the quotient estimate, the restriction theorem and the limit.

\subsection{Relation to earlier work}
Guterman and Kudryavtsev developed the method of characteristic
sequences for unital nonassociative algebras \cite{GK20} and
characterized the realizable sequences \cite{GKseq}. Their work
also covers quadratic algebras and Fibonacci bounds \cite{GK21},
the nonunital setting \cite{GK22}, linear bounds for classes of
algebras and attainable lengths \cite{GKsteady,GKvalues}. The increments
used here record the multiplicities of the positive lengths in an
adapted basis. They agree with the difference sequence for a nonunital
binary algebra in Guterman and Zhilina~\cite{GZ}. Kaygorodov,
Khrypchenko and Lopes~\cite[Lemma~38]{KKL} use the leading components
of products for anticommutative algebras. We apply the filtration
to arbitrary multilinear signatures. Proposition~\ref{prop:slots}
proves the length bound conjectured in \cite[Section~5.3]{KKL}
and determines the maximum at fixed generating dimension.

Our extremal functions optimize over all finite-dimensional models of a
fixed system of identities and, for \(M\), over arbitrary initial
dimensions. In the associative setting Markova \cite{Markova} bounds
length using the radical's nilpotency index and the length of the
quotient. Proposition~\ref{prop:quotient} uses any ideal and measures
its cost by the excess extremum of the same class.

For a fixed tree series, the relation between Hankel rank and minimal
representation dimension is classical \cite{BK,BLB,HO,KMW}. An account
over arbitrary fields is given in \cite[Theorem~2.4]{KMW}. Hankel
matrices also measure the complexity of homogeneous nonassociative
polynomials in arithmetic circuits \cite{FLOS}. We use the syntactic
quotient of a tree series with two additional constraints. The
functional must respect all instances of the identities, and its
quotient must account for a prescribed dimension \(k\) in degree one.
The second constraint explains the term \(k\) and the omission of the
first rank in \eqref{eq:intromin}. Section~\ref{sec:compression}
explains how the restriction step relates to work on finite rings
and linear independence of polynomials.

\section{The length filtration}\label{sec:filtration}

Fix a generated pair \((A,S)\) and put \(k=\dim S\).
A word is a rooted ordered tree with internal vertices labelled by
operations of their prescribed arities. Its leaves carry the inputs.
Let \(F_0=0\), and for \(j\ge1\) set
\[
 F_j=F_j(A,S)=\Span_K\{w(s_1,\ldots,s_m):1\le m\le j,\ s_i\in S\}.
\]
Here the span ranges over all words with the indicated numbers of
leaves. Multilinearity allows the \(s_i\) to be taken from any basis
of \(S\). Since \(S\) generates \(A\), we have
\(\bigcup_j F_j=A\). The \emph{length profile} is the finite-support
sequence
\[
 a_j=\dim F_j-\dim F_{j-1}\quad(j\ge1).
\]
Thus \(a_1=k\), \(\sum_j a_j=\dim A\), and \(L(A,S)=\max\{j:a_j>0\}\).
The prescribed dimension \(k\) can exceed the smallest generating
dimension of \(A\). In the squaring example with \(B=2\) the profile
is \((1,1,0,1)\), with trailing zeros suppressed. Thus \(F_2=F_3\)
can hold even though generation has not stopped.

In a positive grading \(G=\bigoplus_{j\ge1}G_j\), each operation maps
homogeneous inputs into the component indexed by the sum of their
degrees. A degree \(j\) is \emph{occupied} if \(G_j\ne0\).

\begin{lemma}[Passage to the associated graded algebra]\label{lem:gr}
The algebra \(G=\gr_F A=\bigoplus_{j\ge1}F_j/F_{j-1}\) belongs to
\(\V\), is generated by \(G_1\), and satisfies \(\dim G_j=a_j\).
Conversely, every nonzero finite-dimensional positively graded member of
\(\V\) generated by its degree-one part has profile \((\dim G_j)_j\)
on that part.
\end{lemma}

\begin{proof}
For an \(s\)-ary operation \(\omega\),
\(\omega(F_{i_1},\ldots,F_{i_s})\subseteq F_{i_1+\cdots+i_s}\).
Changing a representative in one input by a vector one step lower
changes the output by a vector at least one step lower. This defines
the induced graded operations. On homogeneous inputs all terms in
an identity have the same total degree, so the original equality
projects to that graded piece. Multilinearity extends it to arbitrary
inputs. Words with exactly \(j\) leaves span the \(j\)-th quotient,
proving generation. Conversely, words on \(G_1\) have degree equal
to their number of leaves. Generation and the direct sum decomposition
give \(F_j(G,G_1)=\bigoplus_{i\le j}G_i\).
\end{proof}

\Needspace{8\baselineskip}
\begin{lemma}[Dimension bound]\label{lem:dimension}
For \(B=\dim A-\dim S\) one has \(L(A,S)\le r^B\).
In particular all the maxima in Section~1 exist, and \(M(0)=1\).
\end{lemma}

\begin{proof}
Start with \(S\), and at each round add the span of all values of
basic operations on the current subspace. A round that adds nothing
leaves a subalgebra containing \(S\), hence gives \(A\). There are at
most \(B\) strict increases, and the greatest length needed to span
the current subspace increases by a factor of at most \(r\) per round.
The all-zero operations on a space of dimension \(k\) give an admissible
pair for every \(k\ge1\). Even the maximum over unbounded \(k\) at
fixed \(B\) ranges over a nonempty subset of \(\{1,\ldots,r^B\}\).
\end{proof}

\begin{remark}\label{rem:padding}
Adjoining \(h\) independent vectors on which all products vanish,
and including them in the generating space, replaces \((\dim A,k)\)
by \((\dim A+h,k+h)\). Indeed, take the direct sum with the zero
algebra on \(K^h\). All defining identities have degree at least two,
and the new directions occur at length one. This preserves both length
and excess. It gives no way to increase the total dimension while
keeping \(k\) fixed.
\end{remark}

\section{Exact dimensions and length profiles}\label{sec:profiles}

\subsection{The free algebra and its contexts}
Fix \(k\ge1\). Start from the vector space on all \(\Omega\)-trees
with leaves labelled by \(x_1,\ldots,x_k\). The operations graft
trees under a new root and extend by multilinearity. A \emph{context}
is such a tree with one distinguished leaf replaced by a hole, denoted
\(\square\). We include \(\square\) alone. Write \(C[u]\) for insertion
into the hole and \(|C|\) for the number of ordinary leaves of \(C\).

Take the span of all
\[
 C[p(t_1,\ldots,t_s)],\qquad p\in\R,
\]
where the \(t_i\) are trees and \(s\) is the degree of \(p\).
This span is an ideal, since an operation with one such input and
trees in the other slots simply enlarges the context. It is homogeneous
because each term uses each \(t_i\) once. The quotient
\(P=P(k)=\bigoplus_{j\ge1}P_j\) satisfies \(\R\) by multilinear
expansion, and evaluations in any member of \(\V\) factor through it.
This gives the relatively free algebra, with \(\dim P_1=k\).
There are finitely many trees of each degree, since a tree with
\(j\) leaves has at most \(j-1\) internal vertices. In particular
each \(P_j\) is finite-dimensional. This construction works over
finite fields without passing to multilinear consequences of
arbitrary polynomial identities.

For instance, for a binary product the context
\(C=(x_1\,\square)x_2\) has \(|C|=2\) and sends a tree \(t\) to
\((x_1t)x_2\). Write \(|t|\) for the number of leaves of \(t\).
Extend \(f\in P_d^*\) by zero on all other degrees. Its context
matrices are
\begin{equation}\label{eq:hankel}
 H_j(f)=\big(f(C[t])\big)_{\substack{t\ \mathrm{a\ tree},\ |t|=j\\
                                      C\ \mathrm{a\ context},\ |C|=d-j}},
 \qquad r_j(f)=\rank_K H_j(f),\qquad 1\le j\le d.
\end{equation}
Rows are indexed by trees and columns by contexts. Replacing the rows
by a basis of \(P_j\) does not change the rank. For \(f\ne0\) the
last block has rank one. For a finite family \(\cF\) of homogeneous
functionals, let \(R_j(\cF)\) be the rank of the horizontal
concatenation of all blocks \(H_j(f)\) with \(\deg f\ge j\).
The tree rows are common to all these blocks. An empty concatenation
has rank zero.

For one functional, the ideal below is the zero class of its
syntactic congruence \cite[Lemma~5.11]{FS}. Translations with
arbitrary elements in the other slots reduce to tree contexts
by multilinearity. Intersecting the resulting ideals gives the
simultaneous version.

\begin{lemma}[Context quotient]\label{lem:context}
The largest ideal of \(P\) contained in \(\bigcap_{f\in\cF}\ker f\) is
\[
 I_{\cF}=\{u\in P:f(C[u])=0\text{ for all contexts }C
                                     \text{ and all }f\in\cF\}.
\]
It is homogeneous and \(\dim(P/I_{\cF})_j=R_j(\cF)\).
\end{lemma}
\begin{proof}
The context \(\square\) gives the required containment. A context
applied to an ideal element stays in that ideal, proving maximality
once the ideal property is established. For that property, test an
operation with one input in \(I_{\cF}\) by an arbitrary outer context.
Expand the other inputs into trees. In each summand the operation
and outer context compose to another context on the chosen input,
so the test vanishes. For fixed \(C,f\) only the degree
\(\deg f-|C|\) of the input can contribute. Hence each homogeneous
component separately passes the tests. In degree \(j\) their common
kernel is \(I_{\cF}\cap P_j\), and their joint rank is \(R_j(\cF)\).
\end{proof}

\subsection{Realizing a profile and minimizing dimension}
\begin{theorem}[All finite profiles]\label{thm:profiles}
Fix a sequence of nonnegative integers \((a_j)_{j\ge1}\) of finite
support, with \(a_1=k\ge1\) and last nonzero term \(a_d\).
It occurs as the length profile of a pair in \(\V\) if and only if
there exists a finite family of homogeneous functionals of degrees
at most \(d\) on \(P(k)\), with at most \(a_j\) functionals of
each degree \(j\), such that
\begin{equation}\label{eq:profiles}
                   R_j(\cF)=a_j\qquad(1\le j\le d).
\end{equation}
\end{theorem}
\begin{proof}
Given such a family, the context quotient has no degrees above \(d\).
Its degree-one dimension is exactly \(k\) by the condition at \(j=1\).
Apply Lemma~\ref{lem:gr} to this quotient with its degree-one space.

Conversely, replace a realizing pair by \(G=\gr_F A\) and map
\(P(k)\) onto \(G\) by choosing a basis of \(G_1\). Pull back a basis
of each \(G_j^*\) through this map. The kernel of the map lies in
\(I_{\cF}\) because it is an ideal. Any element outside that kernel
has a nonzero homogeneous component in the image, and one of the
chosen functionals detects this component with context \(\square\).
Thus the kernel equals \(I_{\cF}\). Lemma~\ref{lem:context} proves
\eqref{eq:profiles}.
\end{proof}

Thus the feasibility test has bounded size. Use \(a_j\) slots in
degree \(j\), allowing zero functionals. The condition of rank \(a_j\)
requires that all minors of size \(a_j+1\) vanish and, if \(a_j>0\),
some minor of size \(a_j\) be nonzero. The same family must work
at every degree.
When only the final length is prescribed, one functional suffices,
with a correction to the generating dimension.

\begin{theorem}[Minimum dimension at exact length]\label{thm:min}
For \(k,d\ge1\), the least dimension of a member of \(\V\) generated
by a \(k\)-dimensional space with length exactly \(d\) is given by
\eqref{eq:intromin}. Here a minimum over the empty set is \(+\infty\)
and an empty sum is zero. In particular,
\[
 \Lambda(N,k)=\max\{d:1\le d\le r^{N-k},\ \Nmin(k,d)\le N\}.
\]
\end{theorem}

\begin{proof}
For any realizing pair pass to its grading, and pull back any nonzero
functional of degree \(d\) from this graded quotient of \(P(k)\).
A row of \(H_j(f)\) depends only on the image of the row tree in
\(G_j\). Hence \(r_j(f)\le \dim G_j\). Summing gives
\(k+\sum_{j=2}^d r_j(f)\le\dim A\), the required lower bound on
the model dimension.

Conversely, for each nonzero \(f\in P_d^*\), the context quotient by
\(I_{\{f\}}\) has top degree \(d\), and its degree-one dimension
\(r_1(f)\) lies between \(1\) and \(k\). Indeed, the quotient is
generated in degree one and its top component is nonzero. Add
\(k-r_1(f)\) zero-product directions as in Remark~\ref{rem:padding}.
The resulting dimension is \(k+\sum_{j=2}^d r_j(f)\), and the top
degree stays \(d\). A minimum exists whenever \(P_d\ne0\), since
the rank sums are nonnegative integers. Lemma~\ref{lem:dimension}
bounds the search for the maximum.
\end{proof}

\begin{example}[A missing layer and a missing generator]\label{ex:rank}
In the unrestricted binary signature on two generators let \(f\)
pick out the single word \((x_1x_1)(x_1x_1)\) with coefficient one.
The four ranks are \((1,1,0,1)\). Only the leaf \(x_1\), the subtree
\(x_1x_1\), and the full tree can contribute a nonzero row. The
associated quotient has dimension three. Restoring the second
generator gives profile \((2,1,0,1)\) and dimension four, which is
minimal by \(4\le 2^{N-2}\). Thus a zero increment need not terminate
generation, and the full Hankel rank can undercount the required
dimension at prescribed \(k\).
\end{example}

\begin{corollary}[A finite rank problem for the excess]\label{cor:rankbudget}
Let \(c(d)\) be the least excess of any pair of length \(d\), or
\(+\infty\) if no such pair exists. Then \(c(d)=\Nmin(d,d)-d\) and
\begin{equation}\label{eq:rankbudget}
 M(B)=\max\{d:1\le d\le r^B,\ c(d)\le B\}.
\end{equation}
\end{corollary}
\begin{proof}
Restricting the generating dimension to \(d\) gives
\(c(d)\le\Nmin(d,d)-d\). Conversely, pass to the grading of
any model of length \(d\)
and choose a nonzero word of degree \(d\) on degree-one basis elements.
At most \(d\) distinct elements occur. The graded subalgebra they
generate keeps degree \(d\) and has no larger excess, since its
components above degree one are subspaces of the old ones. Bring the
generating dimension up to \(d\) by Remark~\ref{rem:padding}.
This proves the reverse inequality whenever \(d\) is realizable.
Otherwise both minima are infinite. Equation~\eqref{eq:rankbudget}
now follows from Lemma~\ref{lem:dimension}.
\end{proof}

Only finitely many matrix sizes occur at fixed excess. An infinite
identity system need not present the relation spaces effectively.

\section{Quotients and dimension cuts}\label{sec:cuts}

Write \(M_{\V}\) when the class must be specified. Let \(I\) be an
ideal, so an operation with at least one input in \(I\) takes its
value in \(I\). If \(\bar S\) denotes the image of \(S\) in \(A/I\),
the excess lost on passing to this quotient is
\[
 d_S(I)=\dim I-\dim(I\cap S).
\]
This subtraction matters even for a large ideal, since directions
already in \(S\) carry zero excess cost.

\begin{proposition}[Quotient bound]\label{prop:quotient}
For every generated pair in \(\V\) and every ideal \(I\),
\begin{equation}\label{eq:quotient}
 L(A,S)\le L(A/I,\bar S)\,M_{\V}\bigl(d_S(I)\bigr).
\end{equation}
For this inequality the zero quotient has length one.
\end{proposition}
\begin{proof}
If \(I=A\), this is the definition of the extremal bound. Otherwise
put \(u=L(A/I,\bar S)\) and \(U=F_u(A,S)\). Since evaluation commutes
with the quotient map, \(A=U+I\). As \(S\subseteq U\),
\[
 \dim A-\dim U=\dim I-\dim(I\cap U)\le d_S(I).
\]
Thus \(L(A,U)\le M_{\V}(d_S(I))\). Expand each input from \(U\) as
a linear combination of words of length at most \(u\) in \(S\).
Multilinearity gives \(L(A,S)\le u L(A,U)\).
\end{proof}

\begin{proposition}[Cuts in a homogeneous basis]\label{prop:cuts}
Let \(G\) be a nonzero finite-dimensional positively graded member of
\(\V\) generated by \(G_1\).
List the degrees of a homogeneous basis above degree one as
\(d_1\le\cdots\le d_b\), with repetitions, and set \(d_0=1\).
For \(0\le i\le j\le b\),
\begin{equation}\label{eq:cut}
 d_j\le d_i M(j-i).
\end{equation}
Consequently, for all nonnegative integers \(a,c\),
\begin{equation}\label{eq:sub}
                       M(a+c)\le M(a)M(c).
\end{equation}
\end{proposition}
\begin{proof}
Keep \(G_1\) and the first \(j\) listed directions by taking the
quotient by the span of the remaining directions. This span is
an ideal even when the cut splits a homogeneous piece. Indeed, an
operation involving one discarded direction has degree strictly
greater than that direction and so belongs to the discarded span.
The resulting quotient has length \(d_j\). Its further quotient
retaining the first \(i\) directions has length \(d_i\), and the
intervening ideal has excess cost \(j-i\). Apply
Proposition~\ref{prop:quotient}. For \eqref{eq:sub}, grade a model
attaining \(M(a+c)\), of actual excess \(b\le a+c\), and take
\(i=\min(a,b)\), \(j=b\). Then \(d_i\le M(a)\) and \(b-i\le c\).
\end{proof}

In the squaring example of Section~1, \(d_i=2^i\) and
\(M(c)=2^c\) in the unrestricted one-product class. Every inequality
in \eqref{eq:cut} is then an equality. For an arbitrary member of
\(\V\), the cut is performed after grading. No ideal realizing
the same cut in the original algebra is required.

We recall the short subadditivity argument of Fekete's lemma.
Put \(u(B)=\log M(B)\). By \eqref{eq:sub}, \(u\) is subadditive
and \(u(0)=0\). For each fixed \(b\ge1\), writing \(B=qb+s\) with
\(0\le s<b\) yields
\[
 u(B)\le qu(b)+\max_{0\le j<b}u(j).
\]
Divide by \(B\), take the upper limit, and then take the infimum
over \(b\). The lower limit is at least that infimum by definition.
This proves the excess part of \eqref{eq:rate}. The total-dimension
limit requires control of the generating space.

\section{Restricting the generating space}\label{sec:compression}

The bound of \(d\) generators in Corollary~\ref{cor:rankbudget}
can be exponential in \(B\). We now find a sublinear allowance by
preserving all small homogeneous components and a nonzero vector
in each remaining component.

\subsection{A common subspace for several targets}
For one bilinear map with values spanning \(W\), the bound
\(\dim W+1\) is classical. Give \(V\oplus W\) the product defined by
the map on \(V\times V\), with all products involving \(W\) zero.
Its square is \(W\) and its cube is zero. Applying
Kruse and Price~\cite[Theorem~5.1]{KP} to a minimal subalgebra
whose square is \(W\) gives the bound by projecting onto \(V\).
See also Poonen~\cite[Corollary~10.3]{Poonen} for symmetric maps.
We need one subspace for several targets and maps of different arities.

\begin{lemma}[Simultaneous restriction]\label{lem:restrict}
Let \(V\) be a finite-dimensional \(K\)-space. Consider at most
\(n\) target spaces \(W\), each of dimension at most \(t\).
For each target, suppose that the values of a finite family of
multilinear maps \(V^a\to W\), \(0\le a\le D\), span \(W\). A map with \(a=0\) supplies a fixed vector.
Assume \(n,t,D\ge1\). There is a single subspace \(U\subseteq V\)
such that the restricted values still span every target and
\begin{equation}\label{eq:restrict}
  \dim U\le t+D-1+
  \begin{cases}
     \lceil\log_q n\rceil,& K=\Fq,\\
     0,& K\text{ infinite}.
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
\emph{Finite field.}
Suppose \(K=\Fq\). First fix a nonzero scalar multilinear form \(T\)
of arity \(a\ge1\) on \(V\). Consider those hyperplanes \(H\) on
which \(T|_{H^a}=0\). The normals of these hyperplanes span a
space of dimension at most \(a\) in \(V^*\). To see this, take a
maximal independent set of their normals, extend it to a basis of
\(V^*\), and use the dual basis in \(V\). Some tuple of \(a\) basis
vectors has nonzero value under \(T\). For each of the selected
normals the corresponding dual basis vector must occur in the tuple,
since all other basis vectors lie in its kernel. This proves the
claim. In particular there are at most \((q^a-1)/(q-1)\) such
hyperplanes. A nonzero constant vanishes on none.

For each target \(W\) and each nonzero \(\lambda\in W^*\), choose
one map whose composition with \(\lambda\) is nonzero. If restriction
to a hyperplane loses spanning, a nonzero functional annihilates all
restricted values for some target. The corresponding chosen form then
vanishes on that hyperplane. Thus at most
\[
      n(q^t-1)\frac{q^D-1}{q-1}
\]
hyperplanes are excluded. If \(m=\dim V\ge t+D+\lceil\log_q n\rceil\),
then
\[
     q^m-1\ge n q^{t+D}-1>n(q^t-1)(q^D-1).
\]
Since \(V\) has \((q^m-1)/(q-1)\) hyperplanes, we can restrict to one
that preserves spanning. Repeat until \eqref{eq:restrict} holds.

\emph{Infinite field.}
For a subspace \(U\) and each target define \(E_i(U)\) to be the span
of all values in which at most \(i\) slots are unrestricted in \(V\)
and the other slots take inputs in \(U\). Write
\(m_i(U)=\dim W-\dim E_i(U)\). Then
\[
 t\ge m_0(U)\ge m_1(U)\ge\cdots\ge m_D(U)=0.
\]
Whenever \(m_i(U)>m_{i+1}(U)\), choose a value in
\(E_{i+1}(U)\setminus E_i(U)\) given by a single evaluation.
Leaving one of its \(i+1\) unrestricted slots open gives a nonzero
linear map from \(V\) to \(W/E_i(U)\). For \(v\) outside its kernel,
the value with \(v\) in that slot belongs to \(E_i(U+Kv)\) and
lies outside \(E_i(U)\). Avoid all the finitely many such kernels
at once, which is possible over an infinite field.

Starting from \(U_0=0\), use this choice at each step to form
\(U_{\ell+1}=U_\ell+Kv\). For \(i<D\) the new deficit is at most
\(\max\{m_i(U_\ell)-1,m_{i+1}(U_\ell)\}\), since all deficits
are nonincreasing. Induction on \(\ell\) gives
\[
     m_i(U_\ell)\le\max\{0,t+D-1-i-\ell\}\qquad(0\le i<D),
\]
using \(m_D=0\) at the last step of the flag. Thus every target
has \(m_0=0\) after \(t+D-1\) choices.
\end{proof}

\noindent\textit{Relation to polynomial restrictions.}
The infinite-field case also follows from the small-witness
lemma of Bhargava, Saraf and Volkovich~\cite{BSV}. For one nonzero
target, the coordinate polynomials of
\(\sum_i z_iT_i(X_1,\ldots,X_{a_i})\) are independent by spanning.
Here \(T_i\) are the given maps, the tags \(z_i\) are independent
scalar variables, and \(X_1,\ldots,X_D\) are vector variables.
The lemma leaves at most \(\dim W-1\) scalar variables free while
preserving independence after generic specialization of the rest.
A nonzero coefficient minor permits specialization over the infinite
field \(K\). The inputs now lie in the span of \(D\) fixed vectors
and at most \(\dim W-1\) coordinate directions. The values still
span \(W\), since any annihilating functional would give a linear
relation among the specialized polynomials. For several targets,
spanning on a tuple of \(t+D-1\) vectors is certified for each by a
nonzero minor in the tuple coordinates. Their product is nonzero
somewhere over \(K\).

\smallskip
The field dependence in \eqref{eq:restrict} has a simple explanation.
Take \(V=\Fq^m\) and, as separate scalar targets, one linear form
for every line in \(V^*\). On any proper subspace at least
one of these forms vanishes. Here \(t=D=1\) and
\(n=(q^m-1)/(q-1)\), so a logarithmic dependence on the number of
targets is unavoidable over a fixed finite field.

\subsection{Compression of a graded algebra}
For \(B\ge1\) define the integer
\begin{equation}\label{eq:g}
 \GR(B)=\lceil\log B\rceil-1+
    \min_{h\in\{1,\ldots,B\}}\left(\left\lfloor B/h\right\rfloor+r^h\right),
 \qquad \GR(0)=1 .
\end{equation}
This function satisfies \(\GR(B)\sim B/\log_r B\). Indeed, put
\(u=\log_r B\). For \(h\ge u\) the second summand inside the minimum
is at least \(B\), and for \(h<u\) the first is at least \(B/u-1\).
For the upper estimate take \(h=\lfloor u-2\log_r u\rfloor\)
for all sufficiently large \(B\). Then \(h\sim u\) and
\(r^h\le B/u^2\).

\begin{theorem}[Compression over the original field]\label{thm:compress}
Let \(G\ne0\) be a finite-dimensional positively graded
\(\Omega\)-algebra generated by \(G_1\), with \(\sum_{j>1}\dim G_j\le B\). There is a subspace \(U\subseteq G_1\)
of dimension at most \(\GR(B)\) such that the graded subalgebra
generated by \(U\) has exactly the same occupied degrees as \(G\).
For \(B\ge1\), if \(h\) is the smallest minimizer in \eqref{eq:g}, every
component above degree one of dimension at most \(\lfloor B/h\rfloor\)
is retained in full.
\end{theorem}
\begin{proof}
If only degree one is occupied, take any line in \(G_1\). Otherwise
fix the smallest minimizing \(h\) and put
\[
                   t=\lfloor B/h\rfloor,\qquad D=r^h .
\]
Call a component above degree one large when its dimension exceeds
\(t\). There are at most \(h-1\) large components, since
\(h(t+1)>B\).

For each occupied \(j>1\), the space \(G_j\) is spanned by root
operations on homogeneous inputs of positive degrees summing to \(j\).
In each of these expressions expand every large input component by
the same rule, recursively. Leave degree-one inputs as independent
slots, and for every other terminal component substitute its basis
vectors in all possible ways. Each path below the root passes
through at most \(h-1\) expanded vertices, since their degrees
strictly decrease and they all correspond to large components.
Thus there are at most \(r^h\) free slots. These finitely many multilinear maps on \(G_1\),
including fixed vectors for zero free slots, have values spanning \(G_j\).

For small \(G_j\) keep the whole family. For large \(G_j\),
compose with a nonzero functional on \(G_j\) only at the root,
after expansion. The target is then \(K\). There are at most \(B\)
targets, each of dimension at most \(t\). Lemma~\ref{lem:restrict}
supplies a common \(U\) of dimension at most
\(t+D-1+\lceil\log B\rceil=\GR(B)\), since \(q\ge2\) in the finite case.

Let \(H\) be the subalgebra generated by \(U\). Proceed in increasing
order of the occupied degrees \(j>1\). Every fixed basis vector used
at a terminal component in the family for \(j\) belongs to a smaller
degree that has already been retained in full. Hence every restricted
value before the final projection belongs to \(H_j\). At a small
root these values span \(G_j\), while at a large root some value has
nonzero projection. In particular, a nonzero degree above one
survives, forcing \(U\ne0\). No new degree can occur in a graded
subalgebra.
\end{proof}

In general the subalgebra need only meet every occupied degree.
At minimum excess, however, it cannot lose any dimension above degree one.

\begin{corollary}[Stabilization at each length]\label{cor:stabilize}
For every \(B\ge0\) and every \(k\ge\GR(B)\),
\[
     \Nmin(k,d)=k+c(d)\quad\text{for all }d\text{ with }c(d)\le B .
\]
\end{corollary}
\begin{proof}
Grade a pair of length \(d\) and excess \(c(d)\), and apply
Theorem~\ref{thm:compress} with bound \(B\). The subalgebra
has length \(d\), so its excess is at least \(c(d)\).
Each component above degree one is a subspace of the original
component. Thus equality holds in every such degree.
Raise the generating dimension to \(k\) by Remark~\ref{rem:padding}.
The reverse bound follows from the definition of \(c(d)\).
\end{proof}

\section{The growth rate and finite approximation}\label{sec:rate}

\begin{proposition}[Profiles up to a fixed excess]\label{prop:finite}
For each integer \(b\ge0\) there is a finite set \(\R_b\subseteq\R\)
such that for every \(k\ge1\) the two systems have exactly the same
length profiles with \(a_1=k\) and \(\sum_{j>1}a_j\le b\).
In particular \(M_{\R_b}(B)=M_{\R}(B)\) for all \(0\le B\le b\).
\end{proposition}
\begin{proof}
Rename variables in each degree \(d\) by a common list
\(x_1,\ldots,x_d\). For \(2\le d\le r^b\) the space of formal
multilinear polynomials on these variables is finite-dimensional.
Select a basis of the span of the degree-\(d\) defining identities
from the list itself, keeping the corresponding original identities.
The union of the selected finite sets is \(\R_b\).

Take any profile on the stated budget for \(\R_b\), and use
Lemma~\ref{lem:gr} to realize it by a graded algebra. All its
degrees above \(r^b\) vanish by Lemma~\ref{lem:dimension}.
On positive homogeneous inputs every word with more than \(r^b\)
leaves therefore vanishes. In the lower degrees the selected bases
imply all the required identities by linearity. This graded model
satisfies \(\R\), proving the only nontrivial inclusion.
\end{proof}

The quantifier over \(k\) is uniform because the selected spaces use
the variables of an identity, independently of the number of generators
of a model. The proof preserves the profile. For example, at \(b=0\)
the selected list is empty even for the identity \(xy=0\). A
one-dimensional algebra spanned by an idempotent has the required
profile, but only after grading does its product vanish.

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
Take \(d=M(B)\). Then \(c(d)\le B\). By
Corollary~\ref{cor:stabilize}, for every \(k\ge\GR(B)\) there is a
model of length \(d\) with \(k\) generating directions in total
dimension at most \(k+B\). This proves the equality in
\eqref{eq:comparison}, since the reverse inequality holds by definition.
Taking \(k=\GR(B)\) gives the upper bound for \(M(B)\). The lower
bound follows since every nonzero pair of dimension at most \(B+1\)
has excess at most \(B\).

Let \(\sigma=\inf_{b\ge1}\log M(b)/b\). Section~\ref{sec:cuts}
proved that \(\log M(B)/B\to\sigma\). Fix \(0<\varepsilon<1\) and set
\(B=\lfloor(1-\varepsilon)N\rfloor\). Since \(\GR(B)=o(B)\), for all
large \(N\) one has \(B+\GR(B)\le N\), and hence
\[
             \log M(B)\le\log\Lambda(N)\le\log M(N-1).
\]
After division by \(N\), the lower limit is at least
\((1-\varepsilon)\sigma\) and the upper limit at most \(\sigma\).
Letting \(\varepsilon\) tend to zero gives \eqref{eq:rate}.

For \(\R_0\subseteq\R\) we have \(\sigma(\R_0)\ge\sigma(\R)\).
In the other direction, Proposition~\ref{prop:finite} gives for
each \(b\ge1\)
\[
 \inf_{\substack{\R_0\subseteq\R\\\R_0\ {\rm finite}}}\sigma(\R_0)
 \le \sigma(\R_b)\le\frac{\log M_{\R_b}(b)}b
                    =\frac{\log M_{\R}(b)}b.
\]
Taking the infimum over \(b\) proves \eqref{eq:approx}.
\end{proof}

\begin{corollary}[A strict upper bound has a finite witness]\label{cor:strict}
For a real number \(u\), one has \(\sigma(\R)<u\) if and only if
there exist \(b\ge1\) and a finite subset \(\R_0\subseteq\R\) with
\[
             \Lambda_{\R_0}(b+\GR(b),\GR(b))<2^{ub}.
\]
\end{corollary}
\begin{proof}
Choose \(b\) with \(M_\R(b)<2^{ub}\) and use \(\R_b\) for the
forward implication. Conversely, \eqref{eq:comparison} and
monotonicity give \(M_\R(b)\le M_{\R_0}(b)<2^{ub}\).
\end{proof}

The strict inequality is important. For associative algebras with
one product, \(F_{j+1}=F_j+F_j S\), so every strict step costs a
dimension and \(M(B)\le B+1\). The ideal generated by \(x\) in
\(K[x]/(x^{B+2})\), viewed as an algebra generated by \(x\), attains
this bound. Its class has \(\sigma=0\), yet \(M(b)>1\) for every
\(b\ge1\). Thus replacing both strict inequalities in
Corollary~\ref{cor:strict} by weak ones fails at \(u=0\).

\section{Exact length bounds}\label{sec:examples}

The first two examples isolate the effect of varying the generating
dimension. A third application treats an operation of arbitrary arity
and compares the costs of symmetric and skew-symmetric inputs.

\subsection{An exterior algebra calculation}
Suppose \(\operatorname{char}K\ne2\) and impose two identities on
one bilinear product,
\begin{equation}\label{eq:exterior}
               x(yz)=0,\qquad (xy)z+(xz)y=0 .
\end{equation}

In characteristic zero these identities define the variety
\(\mathcal V_{\mathrm{alt}}\) of Mishchenko and Valenti~\cite[Definition~4]{MV}.
Under our characteristic assumption they imply the descendingly
alternative conditions of Guterman and Zhilina~\cite{GZ}. The
binomial lower bounds below also follow from the subset argument
in their proof of Lemma~4.4 for a left-normed word. We give a rank
proof and an exterior algebra construction attaining all those
bounds simultaneously at prescribed \(k\).

\begin{proposition}\label{prop:ext}
For \(k\ge1\) and \(m\ge0\), one has
\[
 \Nmin(k,m+1)=
 \begin{cases}
 k+2^m-1,&m\le k,\\
 +\infty,&m>k .
 \end{cases}
\]
Consequently
\begin{equation}\label{eq:exactext}
 \Lambda(k+B,k)=1+\min\{k,\lfloor\log(B+1)\rfloor\},\qquad
 M(B)=1+\lfloor\log(B+1)\rfloor .
\end{equation}
\end{proposition}
\begin{proof}
The case \(m=0\) uses the zero algebra. For \(m\ge1\), every surviving
word is a left comb, obtained by applying right multiplications
\(R_y(x)=xy\) in succession. These operators anticommute and satisfy
\(R_y^2=0\). Thus a nonzero comb cannot repeat a right input. In
particular \(P_{m+1}(k)=0\) for \(m>k\).

For any nonzero \(f\in P_{m+1}^*\) choose a comb
\(w=R_{y_m}\cdots R_{y_1}x\) on generator letters with \(f(w)\ne0\).
For \(1\le h\le m\), use as rows of \(H_{h+1}(f)\) the combs
starting at \(x\) and using the right inputs in any \(h\)-subset
\(I\) of \(\{1,\ldots,m\}\) in their original order. Use as column
\(J\) the context applying all right inputs outside the \(h\)-subset
\(J\), again in order. When \(I\ne J\) an input repeats and the
entry vanishes. When \(I=J\) it is \(\pm f(w)\).
Thus \(r_{h+1}(f)\ge\binom mh\), and
Theorem~\ref{thm:min} gives the lower bound \(k+2^m-1\).

For attainment take spaces \(S,V\) of dimensions \(k,m\), choose
a surjection \(\pi:S\to V\) and a nonzero \(\lambda\in S^*\).
With \(\bigwedge^{\ge1}V\) denoting the positive part of the exterior
algebra, define
\[
 A=S\oplus\bigwedge\nolimits^{\ge1}V,\qquad
 (s,u)(t,v)=\bigl(0,(\lambda(s)1+u)\wedge\pi(t)\bigr).
\]
The symbol \(1\) here is the scalar in the exterior algebra. Every
product has zero \(S\)-coordinate, giving the first identity.
Anticommutativity of the wedge of two vectors gives the second.
Starting at \(s\) with \(\lambda(s)=1\) produces every decomposable
\(h\)-vector in \(h\) steps. Place \(S\) in degree one and
\(\bigwedge^h V\) in degree \(h+1\) for \(h\ge1\). The grading proves
that the last degree is exactly \(m+1\). The dimension is
\(k+\sum_{h=1}^m\binom mh=k+2^m-1\). Maximization gives
\eqref{eq:exactext}.
\end{proof}

In this class every fixed \(k\) gives bounded length, although \(M\)
is unbounded. Also, the minimum-dimension statement need not extend
to all larger \emph{exact} dimensions. With \(k=1\) and length two,
the words \(x,xx\) already span the algebra, so dimension three is
impossible.

\subsection{Two products and a Fibonacci recurrence}
Write \(f_1=f_2=1\), \(f_{j+2}=f_{j+1}+f_j\). For two bilinear
operations \(\mu_0,\mu_1\), take
\begin{equation}\label{eq:fib}
 \mu_i(\mu_i(x,y),z)=0,\qquad
 \mu_i(x,\mu_{1-i}(y,z))=0\qquad(i=0,1).
\end{equation}
When both children of a vertex are internal, their labels must differ
in any nonzero evaluation.
This gives a version of the characteristic-sequence argument
for Fibonacci bounds \cite{GK20,GK21}.

\begin{proposition}\label{prop:fib}
Over every field, the system \eqref{eq:fib} satisfies
\[
 \Lambda(k+B,k)=M(B)=f_{B+2},\qquad
 \Lambda(N)=f_{N+1},\qquad
 \sigma=\log\bigl((1+\sqrt5)/2\bigr).
\]
\end{proposition}
\begin{proof}
Pass to the length grading and choose a homogeneous basis
\(v_1,\ldots,v_n\) with degrees \(w_1\le\cdots\le w_n\). For each degree above
one, take the basis from products of previously chosen basis vectors,
which span that piece. Record a producing label on each such vector.
No such vector can occur in both slots of a nonzero product, since its label
would have to be simultaneously \(i\) and \(1-i\). Reusing a vector
of degree one gives degree two. Hence \(w_1=\cdots=w_k=1\), the
first higher degree is two if present, and
\(w_j\le w_{j-1}+w_{j-2}\) for \(j\ge k+2\). This gives
\(w_n\le f_{n-k+2}\).

For \(B\ge1\) take a basis \(e_0,\ldots,e_B\) and prescribe the
only nonzero products to be
\[
 \mu_1(e_0,e_0)=e_1,\qquad
 \mu_{j\bmod2}(e_{j-1},e_{j-2})=e_j\quad(2\le j\le B).
\]
An internal left input has label opposite to the root, and an
internal right input has the root label. Thus \eqref{eq:fib} holds
on basis triples and hence identically. The grading
\(\deg e_j=f_{j+2}\) shows that \(e_0\) generates in exact length
\(f_{B+2}\). Adjoin \(k-1\) generators as in Remark~\ref{rem:padding}.
At \(B=0\) use zero products. The characteristic equation
\(z^2=z+1\) gives the asserted rate.
\end{proof}

For example, at excess four the exterior and Fibonacci systems give
lengths three and eight, respectively. In the former case two
generators are necessary to attain the maximum. In the latter case
one generator suffices at all budgets. The total-dimension and excess
rates agree in both examples, although the exact costs of the
generating spaces differ.

\clearpage
\subsection{An operation with prescribed input symmetries}

Let \(s\ge2\) and \(\operatorname{char}K\ne2\). Fix disjoint sets
\(I,J\subseteq\{1,\ldots,s\}\). Take a single \(s\)-ary operation
\(\mu\), skew-symmetric in the slots in \(I\) and symmetric in those
in \(J\), with no other imposed identities. Put \(a=\max\{1,|I|\}\)
and define
\[
 p_1=\cdots=p_a=1,\qquad
 p_j=(s-a+1)p_{j-1}+\sum_{h=2}^a p_{j-h}\quad(j>a).
\]
The bound for \(\Lambda(N)\) below proves the conjecture after
Definition~41 in Kaygorodov, Khrypchenko and Lopes~\cite[Section~5.3]{KKL}.
Their generalized Fibonacci numbers have the coefficients displayed
above. A finite generating set and its span have the same length by
multilinearity. The binary anticommutative case is \cite[Corollary~39]{KKL}.

\begin{proposition}\label{prop:slots}
For this class,
\[
 \Lambda(k+B,k)=
 \begin{cases}
  1,& k<a,\\
  p_{a+B},&k\ge a ,
 \end{cases}
 \qquad
 M(B)=p_{a+B},\qquad \Lambda(N)=p_N .
\]
\end{proposition}
\begin{proof}
If \(k<a\), the operation vanishes on the generating space because
the skew slots require \(a\) distinct basis vectors. Thus the space
is already the whole algebra. Suppose \(k\ge a\). As in
Proposition~\ref{prop:fib}, take a homogeneous basis ordered by degree,
with \(w_1=\cdots=w_k=1\). Each basis vector of degree \(w_i>1\)
can be chosen as a product of earlier basis vectors. Among its inputs
at least \(a\) have distinct indices, even though some of their
degrees may be equal. The remaining \(s-a\) inputs have degree at
most \(w_{i-1}\). Consequently
\[
 w_i\le (s-a+1)w_{i-1}+\sum_{h=2}^a w_{i-h}.
\]
Induction from the last \(a\) initial ones gives
\(w_i\le p_{i-k+a}\) for \(i\ge k-a+1\). Since \(p_j\) is
nondecreasing, this proves all three upper bounds.

For sharpness use the construction in \cite[Remark~42]{KKL}.
On a basis \(e_1,\ldots,e_{a+B}\), put the skew slots first by
renumbering if \(a>1\), and prescribe
\[
 \mu(e_{i-a+1},\ldots,e_i,
      \underbrace{e_i,\ldots,e_i}_{s-a})=e_{i+1}
      \quad(a\le i<a+B).
\]
Extend by the sign of permutations of the skew slots and set all
other basis products to zero. For \(a>1\), the remaining slots have identical
entries, so permutations of \(J\) preserve the table. For \(a=1\) the table
is simply \(\mu(e_i,\ldots,e_i)=e_{i+1}\), valid also for \(I=\varnothing\).
The assignment \(\deg e_i=p_i\) makes the table homogeneous. The
first \(a\) vectors generate, with length \(p_{a+B}\).
Adjoin \(k-a\) zero-product generators for \(k\ge a\). For a total
bound \(N\ge a\), take \(k=a\) and \(B=N-a\). For \(N<a\), or
for \(k<a\), zero multiplication attains length one.
\end{proof}

\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\small
\pdfbookmark[1]{References}{bibliography}


\begin{thebibliography}{99}

\bibitem{BSV}
V. Bhargava, S. Saraf and I. Volkovich,
\emph{Linear independence, alternants and applications},
SIAM J. Comput. \textbf{55} (2026), 28--64.
\doi{10.1137/24M1662084}.
See also \href{https://eccc.weizmann.ac.il/report/2023/032/}{ECCC TR23-032},
Lemma~4.3.

\bibitem{BK}
S. Bozapalidis and A. Kalampakas,
\emph{On the syntactic complexity of tree series},
RAIRO Theor. Inform. Appl. \textbf{44} (2010), 257--279.
\doi{10.1051/ita/2010014}.

\bibitem{BLB}
S. Bozapalidis and O. Louscou-Bozapalidou,
\emph{The rank of a formal tree power series},
Theoret. Comput. Sci. \textbf{27} (1983), 211--215.
\doi{10.1016/0304-3975(83)90100-7}.

\bibitem{FLOS}
N. Fijalkow, G. Lagarde, P. Ohlmann and O. Serre,
\emph{Lower bounds for arithmetic circuits via the Hankel matrix},
in \emph{37th International Symposium on Theoretical Aspects of
Computer Science}, LIPIcs \textbf{154} (2020), 24:1--24:16.
\doi{10.4230/LIPIcs.STACS.2020.24}.

\bibitem{FS}
Z. F\"ul\"op and M. Steinby,
\emph{Formal series of general algebras over a field and their syntactic algebras},
in Z. \'Esik and Z. F\"ul\"op (eds.),
\emph{Automata, Formal Languages, and Related Topics},
University of Szeged, 2009, 55--78.
\href{https://www.inf.szte.hu/~fulop/publ/fulste_09.pdf}{Author's copy}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev,
\emph{Upper bounds for the length of non-associative algebras},
J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GKseq}
A. Guterman and D. Kudryavtsev,
\emph{Characteristic sequences of non-associative algebras},
Comm. Algebra \textbf{48} (2020), 1713--1725.
\doi{10.1080/00927872.2019.1705469}.

\bibitem{GK21}
A. E. Guterman and D. K. Kudryavtsev,
\emph{Length function and characteristic sequences of quadratic algebras},
J. Algebra \textbf{579} (2021), 428--455.
\doi{10.1016/j.jalgebra.2021.04.001}.

\bibitem{GK22}
A. Guterman and D. Kudryavtsev,
\emph{Algebras of slowly growing length},
Internat. J. Algebra Comput. \textbf{32} (2022), 1307--1325.
\doi{10.1142/S0218196722500564}.

\bibitem{GKsteady}
A. Guterman and D. Kudryavtsev,
\emph{Steady growth of length function and Malcev algebras},
J. Algebra Appl. \textbf{23} (2024), 2450233.
\doi{10.1142/S0219498824502335}.

\bibitem{GKvalues}
A. Guterman and D. Kudryavtsev,
\emph{Values of the length function for nonassociative algebras},
Comm. Algebra \textbf{52} (2024), 392--407.
\doi{10.1080/00927872.2023.2241533}.

\bibitem{GZ}
A. E. Guterman and S. A. Zhilina,
\emph{On the lengths of descendingly flexible and descendingly alternative algebras},
J. Algebra \textbf{651} (2024), 187--220.
\doi{10.1016/j.jalgebra.2024.04.004}.
\href{https://arxiv.org/abs/2312.03170}{arXiv:2312.03170}.

\bibitem{HO}
A. Habrard and J. Oncina,
\emph{Learning multiplicity tree automata},
in \emph{Grammatical Inference: Algorithms and Applications}
(ICGI 2006), Lecture Notes in Computer Science \textbf{4201},
Springer, 2006, 268--280.
\doi{10.1007/11872436_22}.

\bibitem{KKL}
I. Kaygorodov, M. Khrypchenko and S. A. Lopes,
\emph{The geometric classification of nilpotent algebras},
J. Algebra \textbf{633} (2023), 857--886.
\doi{10.1016/j.jalgebra.2023.04.028}.

\bibitem{KMW}
S. Kiefer, I. Maru\v{s}i\'c and J. Worrell,
\emph{Minimisation of multiplicity tree automata},
Log. Methods Comput. Sci. \textbf{13} (2017), no.~1, article 16, 1--25.
\doi{10.23638/LMCS-13(1:16)2017}.

\bibitem{KP}
R. L. Kruse and D. T. Price,
\emph{Enumerating finite rings},
J. London Math. Soc. (2) \textbf{2} (1970), 149--159.
\doi{10.1112/jlms/s2-2.1.149}.

\bibitem{Markova}
O. V. Markova,
\emph{On the relationship between the length of an algebra and the index
of nilpotency of its Jacobson radical},
Math. Notes \textbf{94} (2013), 636--641.
\doi{10.1134/S0001434613110047}.

\bibitem{MV}
S. Mishchenko and A. Valenti,
\emph{On almost nilpotent varieties of subexponential growth},
J. Algebra \textbf{423} (2015), 902--915.
\doi{10.1016/j.jalgebra.2014.10.038}.

\bibitem{Poonen}
B. Poonen,
\emph{The moduli space of commutative algebras of finite rank},
J. Eur. Math. Soc. \textbf{10} (2008), 817--836.
\doi{10.4171/JEMS/131}.

\end{thebibliography}
\end{document}